\documentclass[12pt]{article}
\usepackage{amsmath,amssymb,amsfonts,mathtools}
\usepackage[top=2cm,bottom=2cm,left=2.5cm,right=2cm]{geometry}
\usepackage{amsthm,enumitem,booktabs}
\usepackage[T1]{fontenc}
\usepackage{xcolor}
\usepackage[bottom]{footmisc}
\usepackage[affil-it]{authblk}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\hypersetup{pdftitle={Identification in hierarchical causal models with deterministic marginal constraints},
            pdfauthor={Zhenyu Sun},pdfdisplaydoctitle=true}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newcommand{\PP}{\mathcal P}
\newcommand{\EE}{\mathbb E}
\newcommand{\N}{\mathbb N}
\newcommand{\Bai}{\mathcal N}
\newcommand{\obs}{\mathrm{obs}}
\newcommand{\pa}{\operatorname{pa}}
\newcommand{\Law}{\operatorname{Law}}
\newcommand{\KL}{\operatorname{KL}}
\newcommand{\ind}{\mathbf 1}
\newcommand{\doo}{\operatorname{do}}
\newcommand{\Ber}{\operatorname{Bern}}
\newcommand{\eps}{\varepsilon}
\newcommand{\st}{\star}
\newcommand{\cO}{\mathcal O}
\newcommand{\cW}{\mathcal W}
\newcommand{\cI}{\mathcal I}
\newcommand{\cY}{\mathcal Y}
\newcommand{\cM}{\mathcal M}
\newcommand{\cB}{\mathcal B}
\newcommand{\cT}{\mathcal T}
\newcommand{\ct}{\mathsf C}
\newcommand{\ltag}{\mathsf L}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em}
\title{Identification in hierarchical causal models\\with deterministic marginal constraints}
\author{Zhenyu Sun}
\date{}

\begin{document}
\maketitle

\begin{abstract}
A unit outcome that depends on its subunit parents only through their
joint law must respond equally to policies inducing that law at fixed unit
parents. What does this restriction identify?

For finite acyclic graphs on standard Borel spaces we construct a countable
labelled tree. Each branch exhibits two models with the same observations
and different answers. If there is no branch, recursion on the tree gives
a Borel formula for the answer. We also characterize when finite samples
suffice to predict a unit response with vanishing relative entropy risk.

With finite alphabets and exact algebraic policy tables, identification
over observational laws supported on at most \(N\) points reduces to real
quantifier elimination. If at most one assignment per node requires positive
probability, \(N+1\) seed values per node suffice to witness disagreement.
Without a support bound, absence of disagreement at a supplied law is
coanalytic-complete even for a fixed binary graph and one hard intervention.
For the subunit instrument we derive sharp bounds and show that requiring
finite-sample mechanisms can exclude an endpoint without changing either bound.
\end{abstract}

\tableofcontents
\clearpage

\section{What a unit can distinguish}\label{intro}

Consider two ways to treat half the members of a unit. One assigns treatment
with probability \(1/2\) to every member. The other divides the members into
two equally large groups and treats one group. An outcome that depends on the
fraction treated must respond in the same way to both policies in the limit,
provided we hold its other parents fixed. What can we learn from this equality
when one of those parents is unobserved?

Let \(Z\) denote group membership, \(A\) the treatment, and \(Y\) the unit
outcome. Write \(r\) for the distribution of \(Z\) in a unit and \(b\) for
its table of treatment probabilities given \(Z\). The distribution of \(A\) is
\begin{equation}\label{marginal}
                  m(r,b)(a)=\sum_z r(z)b(a\mid z).
\end{equation}
If the other parent of \(Y\) is a latent unit characteristic \(U\), the
response has the form \(K(dy\mid u,m(r,b))\). Replacing it by an arbitrary
kernel of \((u,r,b)\) allows a model to distinguish our two policies.
A pair of such models can therefore give a spurious counterexample to
identification. Conversely, observations made under one policy can determine
a response needed under another.

In ordinary causal graphs, completeness results such as those of
Shpitser and Pearl \cite{SP} explain when a failed identification procedure
can be followed by a counterexample. Weinstein and Blei
\cite[Section~5.3 and p.~36]{WB} use \eqref{marginal} to identify an effect
in a hierarchical model and point out why completeness for a graph of
unrestricted mechanisms need not carry over to the collapsed model.
One can exploit the knowledge that a node is a function of its parents
even when the function is unknown, as in Chen and Darwiche \cite{CD}.
Here marginalization specifies the function itself. It tells us which
histories must give equal responses, even across intervention regimes.
The question is how to retain all such equalities when searching for a
counterexample.

\subsection{One law or all laws}

In the limiting experiment, let \(Q\) be the random joint distribution of
a subunit within its unit. For an index set \(J\) write \(Q_J\) for its
marginal. With observed unit and subunit indices \(U_{\obs}\) and \(S_{\obs}\),
respectively, the data consist of the exact law
\begin{equation}\label{observation}
             o=\Law\bigl(X_{U_{\obs}},Q_{S_{\obs}}\bigr).
\end{equation}
This is the observation in \cite[Assumption~1]{WB}. In particular, if
subunit parents are hidden we still observe the joint distribution of the
visible subunit variables. We may be unable to recover the mechanisms that
produced it.

Fix the graph, the interventions, the admissibility conditions and a target
\(t\), for instance a postintervention outcome law. Write
\[
 \cI(o)=\{t:\text{an admissible model has observation }o
                   \text{ and target }t\}.
\]
Compatibility means \(\cI(o)\ne\varnothing\). The target is \emph{identified
at \(o\)} if \(\cI(o)\) is a singleton. It is \emph{globally identified}
if every compatible law has this property. We call two models with equal
observations and different targets \emph{rivals}. Absence of rivals at \(o\)
means \(|\cI(o)|\le 1\), a statement also true at incompatible laws.

We will allow the observation to range over a specified domain. Recall
that an analytic set is a projection of a Borel set in a product of standard
Borel spaces. In particular every Borel set is analytic. A tree of finite
strings is well founded if it has no infinite branch.

\begin{theorem}[Identification by separation]\label{main}
Consider the finite hierarchical graphs, regimes and Borel targets of
Section~\ref{experiment}, with or without the finite-sample requirement
there. Let \(\cO\) be the space of observational laws and let \(D\subseteq\cO\)
be analytic. There is a countable tree \(T_D\) with labels recording
the possible continuations on each side of a comparison.
\begin{enumerate}
\item Each infinite branch specifies rivals at some \(o\in D\).
Every pair of rival target values at such an observation occurs on a branch.
\item If \(T_D\) is well founded, recursion on the labelled tree gives
a Borel function \(F\)
on \(\cO\) such that
\[
             \cI(o)=\{F(o)\}\qquad(o\in D,\ \cI(o)\ne\varnothing).
\]
Each bit of a Borel encoding of \(F\) is obtained by countable Boolean
operations on tests of the form \(o(C)>r\), with \(C\) in a fixed countable
generating algebra and \(r\) rational.
\end{enumerate}
\end{theorem}

Taking \(D=\cO\) gives a single formula under global
identification. Taking \(D=\{o_0\}\) gives the rival test at a supplied
law. More generally, an analytic family of laws on which uniqueness is
known admits one formula even if uniqueness fails elsewhere.

The two parts of the proof address different issues. First, we must describe
the admissible laws without quantifying over an unrestricted space of
measurable functions. We record each mechanism under a mixture of its input
laws. This keeps it defined on inputs seen only under intervention.
Second, a bit of the answer can have two competing explanations. We follow
both explanations while forcing them to agree on progressively more tests
of \(o\). When this search tree is well founded, the order in which the
explanations fail gives the formula for that bit.

\subsection{How much of the search is necessary?}

With finite alphabets and a bound on the size of a finite support for \(o\),
the search reduces to polynomial constraints (Theorem~\ref{finiteid}).
Allowing countably infinite support permits a fixed binary graph to encode
two arbitrary trees. Associate one number to each tree. The possible
answers form the convex hull of the numbers whose trees have branches
(Theorem~\ref{binary}). In particular, no total Borel rule
can give the answer at every law with a singleton identified set.
This explains the role of the domain \(D\) in Theorem~\ref{main}.

For the instrument in \eqref{marginal} the relevant question has a more
direct answer. Pair each natural table \(b\) with the marginal required by
the new policy. Section~\ref{instrument} shows how much of this distribution
of pairs is missing from the data and which missing responses are nevertheless
forced. Section~\ref{attain} determines when all the remaining responses
can simultaneously take an extreme value.

\section{The limiting experiment and its finite samples}\label{experiment}

\subsection{The information available at a node}

Fix a finite directed acyclic graph. Its unit nodes have index set \(U\)
and its subunit nodes have index set \(S\). Each variable space \(E_v\) is
nonempty and standard Borel. Write \(E_J=\prod_{v\in J}E_v\), with the
empty product a singleton, and equip the probability measures \(\PP(E)\)
with the evaluation \(\sigma\)-field. For a node \(v\), write
\(a_v=x_{\pa_U(v)}\) for the realized unit parents and
\(J_v=\pa_S(v)\) for the set of subunit parents.

In a topological ordering, retain the unit values drawn so far and a
probability measure \(\mu\) on the subunit coordinates visited so far.
Start with mass one on the empty tuple. A natural node uses one of two rules.

\paragraph{A subunit node \(v\).}
Draw an independent uniform seed \(e_v\) on \([0,1]\), once for the unit.
Extend the measure by
\begin{equation}\label{sub}
        \mu'(ds,dy)=\mu(ds)\,k_v(dy\mid a_v,e_v,s_{J_v}).
\end{equation}
Thus \(e_v\) chooses a conditional distribution for use throughout the unit.
Individual draws from that distribution have already been integrated out in
\eqref{sub}.

\paragraph{A unit node \(w\).}
Leave \(\mu\) unchanged and use fresh randomness to draw
\begin{equation}\label{unit}
     X_w\sim K_w(\,\cdot\mid a_w,M_w),\qquad M_w=\mu_{J_w}.
\end{equation}
This step discards any distinction between histories with equal
\((a_w,M_w)\) as far as the response at \(w\) is concerned.
The full measure \(\mu\) remains available for computing later marginals.

All kernels are Borel. At the end put \(Q=\mu\), and only then take the
projection in \eqref{observation}. For example, if the hidden and visible
subunit coordinates are dependent, projecting earlier might remove a
dependence needed to compute a later visible joint law.

Along with observation, fix finitely many regimes. Each replaces selected
unit nodes by constants and selected subunit nodes by prescribed kernels
\(b_v(dy\mid s_{J_v})\). The remaining mechanisms are common to the regimes.
These replacements follow \cite[Definition~2]{WB}. By the \emph{regime law}
we mean the law of \((X_U,Q)\) in that regime. The target is a Borel function
of the list of regime laws with values in a nonempty standard Borel space.
We may restrict the list to a specified Borel domain, for instance to ensure
that an expectation exists. Thus a query can compare two regime laws, but cannot ask for the
joint distribution of a unit's outcomes in two different regimes.

These rules admit a structural interpretation. A Borel kernel with standard
Borel output can be sampled by embedding the output in \([0,1]\) and taking
a generalized inverse at an independent uniform variable, using a fixed
default off the image. This realizes the row noises in \eqref{sub} and the
draw in \eqref{unit}. It also permits a conditional seed distribution given
the unit parents, by sampling it first. Conversely, integrating independent
row noises in a structural mechanism gives \eqref{sub}. Even if a noise
space is arbitrary, a measurable function of the input and noise with
standard Borel output uses only countably many noise events. Indeed, the
preimages of a countable separating generator belong to the \(\sigma\)-field
of countably many measurable rectangles, since the union of all such
countably generated subfields is itself a \(\sigma\)-field. The indicators
of the noise factors give a Cantor-valued noise variable, and measurable
factorization recovers the function.

\subsection{Two support conditions}\label{positivity}

No support condition is implicit. Two optional requirements, imposed in the
observational regime, will matter below.
\begin{enumerate}
\item \emph{Subunit positivity.} For each specified subunit node \(v\) with
countable \(E_{J_v}\), the marginal \(Q_{J_v}\) gives every configuration
positive probability almost surely.
\item \emph{Original mechanism positivity.} For each specified unit assignment
\(x\) at \(w\), require \(K_w(\{x\}\mid a_w,M_w)>0\) almost surely.
For a specified policy \(b\) at \(v\), require that, given \(a_v\), the seed
has positive probability of producing the entire kernel \(b\), almost surely
in \(a_v\). Equality here means agreement at every input in \(E_{J_v}\).
For uncountable input spaces we take the seed probability in the completion
of the uniform law. Lemma~\ref{coding} justifies this convention.
\end{enumerate}
We use finite lists of assignments. These are atomic versions of the
conditions in \cite[Assumptions~2--3]{WB}. Whether the resulting marginal
is observed under other natural policies is a separate question. It is
possible to require absolute continuity of specified laws as a further
Borel restriction, using the \(\eps\)--\(\delta\) criterion on a countable
generating algebra. Full support for a fixed Polish topology can likewise be
tested on a countable base.

\subsection{When can a unit learn its input from rows?}\label{lift}

An ideal unit mechanism reads \(M_w\). With \(n\) subunits it can read only
the \(n\) rows of its subunit parents. We now specify when we require the
ideal response to be approximable from these rows. This is a regime-wise
version of the two convergence requirements in
\cite[Definition~5 and Theorem~6]{WB}.

At a fixed unit node write \((A,M)=(a_w,M_w)\), and let its law be a
mixture, with positive weights, of the context laws in all regimes where
the natural mechanism is used. One may also include regimes in which it
is to be tested despite replacement. Given \((A,M)\), draw \(Y\) from
\(K_{A,M}=K_w(\cdot\mid A,M)\) and, independently of \(Y\), draw rows
\(D_1,D_2,\ldots\) independently with law \(M\). Write \(D^n=(D_1,\ldots,D_n)\).
For a symmetric kernel \(L_n\) let
\begin{equation}\label{risk}
 d_n(A,M)=\int \KL\bigl(K_{A,M}\,\|\,L_n(\cdot\mid A,z)\bigr)
                              \,M^{\otimes n}(dz).
\end{equation}
We call a sequence of these kernels a \emph{lift} if \(d_n\to0\) almost
surely and \(\EE d_n\to0\). Positive mixture weights make this equivalent
to both limits in every specified regime with the same sequence.
Throughout, logarithms are natural. The ideal experiment omits this
requirement. The experiment with lifts requires it at each unit node.

\begin{lemma}[Information criterion]\label{kl}
A lift exists if and only if
\begin{equation}\label{info}
       I_{n_0}:=I(Y;M\mid A,D^{n_0})<\infty
                       \qquad\text{for some }n_0\ge0.
\end{equation}
Here \(D^0\) is empty. For finite \(Y\) the condition always holds.
If the row alphabet is finite, it is equivalent to \(I(Y;M\mid A)<\infty\),
or equivalently to the existence of a kernel \(P_A\) with
\(\EE\KL(K_{A,M}\|P_A)<\infty\).
\end{lemma}

\begin{proof}
Let \(H_n\) be the conditional law of \(Y\) given \((A,D^n)\).
The relative entropy chain rule and conditional independence give
\begin{equation}\label{prediction}
       \EE d_n= I_n+\EE\KL\bigl(H_n\,\|\,L_n(\cdot\mid A,D^n)\bigr).
\end{equation}
Both terms are nonnegative, possibly infinite. Thus finite risk at even
one sample size is necessary. It remains to turn this one finite bound
into convergence for every sufficiently large sample size.

Suppose \(I_{n_0}<\infty\). Apply the chain rule in both orders to the
information that \(M\) and the next \(n-n_0\) rows together give about
\(Y\), conditionally on \(A,D^{n_0}\). This gives
\begin{equation}\label{tail}
 I_{n_0}=I(Y;D_{n_0+1},\ldots,D_n\mid A,D^{n_0})+I_n.
\end{equation}
The first term on the right increases to the information in the infinite tail.
Indeed, write conditional information as the relative entropy of the joint
law with respect to the conditionally independent product. Restricting both
measures to the increasing coordinate fields gives the assertion by
\cite[Corollary~5.2.3]{Gray}. The infinite tail determines \(M\) almost
surely by the strong law on a countable generating algebra. Given \((A,M)\),
the rows supply no further information about \(Y\). The limiting first term
is therefore \(I_{n_0}\), whence \(I_n\to0\).

Choose increasing sample sizes \(n_j\) with \(I_{n_j}\le2^{-j}\).
For \(n_j\le n<n_{j+1}\), average \(H_{n_j}\) over all ordered subsamples
of \(n_j\) distinct rows among the \(n\) rows. The resulting \(L_n\) is
symmetric. Convexity in the predictive law bounds its conditional risk
by the conditional risk of \(H_{n_j}\) on \(n_j\) independent rows.
The expectations of these bounds are summable by \eqref{prediction}.
Consequently the bounds tend to zero both almost surely and in mean.
For the finitely many smaller sample sizes use any symmetric kernels.

For finite \(Y\), \(I_0\le\log|\cY|\), where \(\cY\) is its alphabet.
For a row alphabet of size \(k\), the chain rule gives
\(I_0=I(Y;D^n\mid A)+I_n\le n\log k+I_n\).
Now apply \eqref{prediction} at \(n=0\).
\end{proof}

\begin{example}\label{weak}
Take no unit parents, \(P\) uniform on \([0,1]\), \(M=\Ber(P)\) and \(Y=P\).
The sample mean converges almost surely to \(Y\). Yet each sample size gives
only finitely many possible predictions, each with at most countably many
atoms. Almost surely none puts positive mass at \(P\), so \eqref{risk} is
infinite. If instead \(M=\delta_P\), the first row reveals \(Y\) exactly.
In this case \(I_0=\infty\) and \(I_1=0\).
\end{example}

\paragraph{From the local risk to the whole graph.}
For a fixed regime compare two experiments on the same history space.
Both retain the subunit seeds, the \(n\) realized rows and the unit values.
The ideal experiment draws each natural unit value by \eqref{unit},
ignoring the realized rows. The finite experiment uses \(L_n\) on the
appropriate parent rows. Conditional on the ideal unit history and subunit
seeds so far, the rows are independent with law \(\mu\). Indeed,
\eqref{sub} extends each row independently, and an ideal unit draw given
that history provides no information about the rows.

Let \(P_n^\circ,P_n\) denote these two history laws, respectively, integrating
out the randomizers of the unit draws. In the relative entropy chain rule
the two laws have identical row transitions and replacements. Thus
\begin{equation}\label{graphkl}
 \KL(P_n^\circ\|P_n)
   =\sum_{w\ {\rm natural\ unit}}\EE^\circ d_{w,n}(a_w,M_w)
   \longrightarrow0 .
\end{equation}
By Pinsker's inequality the total variation distance between the two
size-\(n\) laws tends to zero. Choose compatible Polish topologies on the
variable spaces and give the space of row laws the induced weak topology.
Using one infinite sequence of ideal rows, the empirical joint row law
converges almost surely to \(Q\) given the ideal unit values and subunit
seeds. Hence in the finite
experiment the unit values and empirical measure converge jointly in law to
\((X_U,Q)\). Example~\ref{weak} explains why this last convergence alone
cannot characterize lifts. All identification statements below concern
the exact limiting laws.

\section{A formula from the absence of rivals}\label{tree}

\subsection{One probability measure for each mechanism}

A conditional law recovered from observational data may be arbitrary on
inputs that become common after intervention. We face this problem here
even when the whole model is given. We want to replace its kernels by
probability measures without losing any of the regime laws. For this
purpose we are free to choose the input distribution used to record a
kernel.

For nonempty standard Borel spaces \(E,F\) fix a jointly Borel map
\[
 \mathsf D_{E,F}:\PP(E\times F)\times E\longrightarrow\PP(F)
\]
whose section at every \(\gamma\) is a conditional law of the second
coordinate given the first \cite[Corollary~3.6]{BM}. To see the source
of the joint measurability, partition \(E\) by the first \(j\) sets of
a countable generator. On each cell compute the conditional probabilities
of a countable generating algebra of \(F\) by ratios, with a default on
zero denominators. As \(j\) increases, the limits give a code for the
conditional measure almost everywhere by martingale convergence.
The evaluation map on that algebra is a Borel injection of \(\PP(F)\)
into a countable product of intervals. Its image and inverse on the image
are Borel by the Lusin--Souslin theorem. Invalid limits can thus be replaced
measurably by a fixed probability.

For each unit node record a measure on pairs
\(((a_w,M_w),X_w)\), and for each subunit node a measure on pairs
\(((a_v,e_v,s_{J_v}),X_v)\). These measures are free parameters.
Apply \(\mathsf D\) to each and use the same decoded kernel in all regimes.
The input marginals of the codes need not equal the laws generated by
the decoded model.

There is one qualification. A virtual row from \(\mu\) tests a subunit
kernel only almost everywhere, whereas positivity at a policy concerns the
entire kernel. If \(b_1,\ldots,b_l\) are required at node \(v\), record
one additional measure on
\[
                  \bigl(a_v,(e_v,j_v)\bigr),
         \qquad (e_v,j_v)\in[0,1]\times\{0,\ldots,l\}.
\]
Draw this pair conditionally on \(a_v\) using the decoded law. A positive
label \(i\) prescribes \(b_i\) at \emph{every} row, and label zero uses the
ordinary decoded kernel. Require each positive label to have positive
conditional probability almost surely in the observational unit parents.
This gives a sufficient test of positivity on a code. The next lemma
shows why it loses no attainable pair.

\begin{lemma}[Exact representation]\label{coding}
There are a standard Borel space \(\cW\) of admissible codes and Borel maps
\(O,V\) into the observation and target spaces such that
\begin{equation}\label{pairs}
 \{(O(\gamma),V(\gamma)):\gamma\in\cW\}
      =\{(o,t):t\in\cI(o)\}.
\end{equation}
The construction permits both support conditions of
Section~\ref{positivity} and any additional Borel restrictions on the list
of regime laws.
\end{lemma}

\begin{proof}
Run \eqref{sub} and \eqref{unit} with the decoded kernels. Marginals and
kernel products are Borel in the codes, as is integration of a nonnegative
jointly Borel function against a varying probability. These assertions
follow first for rectangles and then by a monotone class argument.
Relative entropy is the supremum of the finite-partition divergences
from a countable generating algebra. Thus \eqref{prediction} with the
conditional predictor \(H_n\), obtained by \(\mathsf D\), expresses \(I_n\)
as a Borel function of the code. Condition \eqref{info} is a countable
union of Borel tests. The specified support tests, including those on the
label probabilities, are likewise Borel. Retaining precisely the codes
passing all tests defines \(\cW\). Sampling the extra seed and label using
one uniform variable shows that every such code defines actual mechanisms.
This gives one inclusion in \eqref{pairs}.

For the converse, first equip an admissible model with labels if needed.
At a subunit node, the set of \((a,e)\) for which the output kernel agrees
with \(b_i\) everywhere has complement
\[
 \{(a,e):\exists z\in E_{J_v},\
             k_v(\cdot\mid a,e,z)\ne b_i(\cdot\mid z)\}.
\]
The displayed set is analytic, so the agreement set is universally
measurable. Mix the relevant laws of \((a,e)\), including observation,
with strictly positive weights. The mixture is \(\lambda\otimes de\),
where \(de\) is uniform seed measure. Choose a Borel set \(S_i\) whose
symmetric difference with the agreement set lies in a Borel null set for
this product. By Fubini, for \(\lambda\)-almost every \(a\) the two seed
sections have equal probability in the completion. This holds under
each of the parent laws in the mixture.

Given \((a,e)\), give label \(i>0\) probability \(\ind_{S_i}(a,e)/(l+1)\) and give zero
the remainder. Under observation, each required label has positive
conditional probability almost surely. In each regime, the labelled
mechanism agrees with the original one almost surely. This
choice of representatives is made for the given model alone.

For each kernel, pool its input laws with positive weights over every
regime where it is used or tested. Append a draw from the kernel to this
pooled input to obtain its code. For a subunit response use a virtual row
from the current \(\mu\), with its parent coordinates retained, on histories
where label zero is used. Normalize the resulting input measure if necessary.
Unused kernels can be given arbitrary codes. By construction the decoded
kernel agrees with the old one almost everywhere for each contributing
input law.

To propagate this agreement, suppose the histories up to a given node
have the same distribution. At a unit draw the conditional laws then agree
almost surely. At a subunit draw the seed and label laws agree first.
Fubini's theorem gives equality of the two response kernels for
\(\mu\)-almost every row at almost every such history and seed. Integrating
as in \eqref{sub} gives equality of the entire updated measure. Induction
proves equality of the regime laws and of the joint laws used in the risk
tests. The observation and the target are consequently unchanged.
\end{proof}

\subsection{Following two explanations of a bit}

Encode \(\cO\) in Cantor space \(2^{\N}\) by the probability tests of
Theorem~\ref{main}, and the target space by any fixed Borel injection into
\(2^{\N}\). Both codes have Borel inverses on Borel images. Here and below
\(\N=\{0,1,\ldots\}\). Denote an observation code by \(x\), and bit \(n\)
of the target code by \(v_n\). For \(b=0,1\) form
\[
 A_n^b=\{x:\exists\gamma\in\cW,\ O(\gamma)\in D,\
       x=\operatorname{code}(O(\gamma)),\ v_n(V(\gamma))=b\}.
\]
These sets are analytic by Lemma~\ref{coding}. Two explanations with a
common \(x\) and opposite bits are precisely what a formula for bit \(n\)
must exclude.

We recall the tree representation in a form that keeps the witnesses.
Write membership in \(D\) with an extra existential coordinate and embed
the witnesses, including \(\gamma\), in Baire space \(\Bai=\N^\N\).
Include membership in the coding images among the tests. The resulting
Borel condition on the observation and witnesses has a
well-founded description by countable unions and intersections of clopen
cylinders, pushing complements to the leaves. At a union a certificate
chooses one child. At an intersection it provides certificates for every
child. All choices fit in one further sequence of integers. A failed
cylinder test on a required finite descent is detected by finitely many
coordinates. The valid augmented witnesses therefore form a closed set,
and induction on the description verifies its projection.

Interleave the witness sequences. This gives trees \(T_n^b\) on pairs of
strings of the same length, over \(\{0,1\}\) and \(\N\), with projections
of the paths equal to \(A_n^b\). For instance, enumerate the forbidden
cylinders of the closed set and at level \(k\) reject prefixes already
violating one of the first \(k\) exclusions. Keep an empty root even for
the empty set. This convention requires no test of whether a surviving
finite string has an infinite continuation.

\begin{proof}[Proof of Theorem~\ref{main}]
Synchronize the two trees only on the observation string. For each \(n\)
the joint tree is
\[
 T_n=\{(s,u,v):(s,u)\in T_n^1,\ (s,v)\in T_n^0\}.
\]
At \((s,u,v)\) record the two lists of allowed one-step extensions
of \((s,u)\) in \(T_n^1\) and of \((s,v)\) in \(T_n^0\). This retains
an extension even when it has no match on the other side. Such an
extension gives a label but no child. Join the labelled trees under
a root whose first choice is \(n\), obtaining \(T_D\).

An infinite branch gives equal observations on every generating test, hence equal laws.
Its witnesses decode to models with different answers. Conversely, rival
values differ on some bit, and both witnesses can be retained on the
corresponding branch.

Suppose the joined tree is well founded. We give the separation recursion
explicitly, following the principle of analytic separation
\cite[Theorem~4.13]{Marker}. For each node of \(T_n\) we want a set of
observations containing the projections of all paths through \((s,u)\)
on side one and none through \((s,v)\) on side zero. Write \([s]\) for
the cylinder with prefix \(s\), and use juxtaposition for concatenation.
Define, by recursion from the children,
\begin{equation}\label{separator}
 C_{s,u,v}=
  \bigcup_{a\in\{0,1\}}\
  \bigcup_{i:\,(sa,ui)\in T_n^1}
  \left([sa]\ \cap\
       \bigcap_{j:\,(sa,vj)\in T_n^0} C_{sa,ui,vj}\right).
\end{equation}
An empty intersection is the whole space. A path on side one supplies
\(a,i\), and its observation belongs to the child set for every competing
\(j\) by induction. A path on side zero supplies \(a,j\) that excludes
its observation for every \(i\). The other value of \(a\) is excluded
by the cylinder. This proves the desired assertion at every node.

At the root of \(T_n\) use the indicator of \(C_{\varnothing,\varnothing,
\varnothing}\) as bit \(n\). The resulting sequence is the correct code on
all compatible laws in \(D\). Decode on the target image, assigning a fixed
default elsewhere. This last Borel operation also uses only countable
Boolean combinations of the original tests.
\end{proof}

\paragraph{Uniformity and decision.}
For a jointly Borel family of conditions with witnesses on fixed standard
Borel spaces, carry a parameter code as an additional coordinate in the
closed set. Fixing its successive prefixes gives a Borel family of trees
and recursion instructions. Their evaluation as well-founded recursions
is asserted only for the well-founded members. For a supplied observation
one can also test compatibility by the existence of a path in the single
witness tree without any target-bit requirement.

Deleting leaves at successor stages and intersecting at limits stabilizes
at a countable stage, since each strict deletion removes a new node from a
countable set. If the root remains, each remaining node has a remaining
child and we can follow a branch. Otherwise \eqref{separator} applies.
One well-foundedness test decides absence of rivals. Recovering a branch
with a well-foundedness oracle may require successive tests on subtrees. Even when the
forbidden cylinders can be enumerated effectively, so that bounded
simulation constructs the tree, there is no resulting finite bound on the
search. An effective construction requires effective descriptions of the tests.
An arbitrary Borel specification carries no such guarantee.

The tree tests equality of \emph{exact} laws. Agreement on a finite
prefix of the observational code need not imply agreement on the next bit. The conclusion supplies no modulus of continuity for \(F\) and
no error bound for a plug-in estimate.

\section{Finite witnesses under a support bound}\label{finite}

Suppose all endogenous alphabets are finite. A seed at a subunit node can
still select a random table with a continuous distribution. We will bound
the number of seed values needed to witness disagreement by counting
observable probabilities that must be preserved. In particular, we do
not discretize the entries of a table.

For a law-valued target, just one extra probability matters. If two laws
differ, some event distinguishes them. Preserving its probability on each
side keeps the laws distinct even if all their other probabilities change.

\begin{theorem}[Finite decision]\label{finiteid}
Let the endogenous alphabets be finite and require \(o\) to be concentrated
on at most \(N\) points, for a fixed integer \(N\ge1\). Allow any subset
of the support conditions of Section~\ref{positivity}, with no further
restrictions on the regime laws. The target is a postintervention law
of observed unit values and observed subunit marginals, or the probability
of a semialgebraic event in these quantities.

Give all numerical inputs as exact real algebraic numbers, for instance
by integer polynomials and rational isolating intervals. These inputs
include intervention tables, policies used only to test positivity,
coefficients defining the event and, for a supplied law, its atom
coordinates and weights. There is a terminating procedure to decide
compatibility and identification at a supplied law and to decide global
identification over this class. It gives a semialgebraic
description of the answer where identified
and finite witnesses wherever disagreement is found.

More precisely, if \(\ell_j\) assignments at node \(j\) require original
mechanism positivity, rivals can be chosen with at most
\begin{equation}\label{bound}
                       B_j=N+\max\{1,\ell_j\}
\end{equation}
seed values at that node in each model. For a scalar event probability
the entire attainable set is semialgebraic in the observation and target
coordinates.
\end{theorem}

\subsection{Preserving one test and all positive assignments}

The key is to change how one seed represents responses at different inputs.
An experiment visits a given node only once. Hence we may couple its
responses at distinct inputs in any way that preserves their individual
laws. This lets one seed value ensure positivity at many inputs.

\begin{lemma}\label{compression}
Given an admissible model as in Theorem~\ref{finiteid}, one can preserve
\(o\) and the expectation of one bounded Borel function in one intervention
regime with the bounds \eqref{bound}.
\end{lemma}

\begin{proof}
Use independent seeds, one at each node. For a fixed seed and input a unit
node returns a value and a subunit node returns its \emph{whole} conditional
table. Compress the seeds in topological order.

At node \(j\) all earlier seeds are now finite. Across the finitely many
regimes there are only finitely many distinct attained inputs to its
natural mechanism. At a unit node identify inputs having equal
\((a_w,M_w)\), even if their histories differ. At a subunit node identify
inputs having equal \(a_v\). Draw a vector \(Z\) of independent outputs,
one for each distinct input, using the current output law there.
Use this vector as the new seed and read the appropriate coordinate.
The conditional distribution at each visited input is unchanged. Thus
each regime retains the joint law of unit values and successive subunit
measures. We use here that the query involves only the separate regime laws.

For each required assignment \(h\), let \(J_h(Z)\) indicate that the output
is \(h\) at \emph{every} attained observational input to this node.
Independence of the coordinates gives
\[
       \EE J_h=\prod_{x\ {\rm attained\ in\ observation}}
                     \Pr\{Z(x)=h\}>0 .
\]
The product is finite. A single indicator \(J_h\) therefore suffices to
preserve positivity for assignment \(h\) at all the attained inputs.

Write \(o\) as a mixture of \(k\le N\) distinct point masses. For fixed
\(Z=z\), integrate over the other seeds and form \(v(z)\in\mathbb R^k\)
from the probabilities of the first \(k-1\) atoms and the interventional
expectation. Restrict \(z\) to a full-measure set on which the observation
remains concentrated on the original \(k\) atoms and all almost sure
requirements at later nodes continue to hold. Such sections exist by
Fubini's theorem, applied also to the events that a later conditional
probability is positive at its reached input. The later mechanisms are
still fixed at this step. Earlier inputs cannot change.

The mean of \((v,(J_h)_h)\) belongs to the convex hull of its range on
this full-measure set. Indeed, the mean belongs to the closed convex hull.
A relative supporting hyperplane through the mean contains the random
vector almost surely, since the signed distance has one sign and mean zero.
Repeat in the smaller affine space until the mean lies in the relative
interior, which is contained in the convex hull. By Carath\'eodory's
theorem we may now use at most \(k+1+\ell_j\) points with positive weights.
The omitted atom probability follows by subtraction.

If \(\ell_j>0\) and the bound \(k+1+\ell_j\) is reached, select one point
realizing each \(J_h=1\), retaining a point just once if selected repeatedly.
Merge the selected points into their weighted average in the \(v\)-coordinates
alone. The resulting list has at least \(k+2\) points in \(\mathbb R^k\).
Choose an affine dependence with sign such that the weight of the merged
point does not decrease. The coefficients sum to zero and are not all
zero, so some unselected point has a negative coefficient. Move along
this dependence until the first weight vanishes. Expanding the merged point in its old
proportions preserves a positive weight for every selected point. Hence
every assignment still has positive probability at every required input,
and \(k+\ell_j\) points suffice. Iteration proves the lemma.
\end{proof}

\subsection{A finite system over the reals}

\begin{proof}[Proof of Theorem~\ref{finiteid}]
For a scalar probability use its indicator in Lemma~\ref{compression}.
For two distinct target laws, take any single measurable set on which
they differ and preserve its probability on both sides. We do not need
to find this set in advance. Its existence ensures that some pair of
finite models still disagrees. For compatibility alone take the zero test.

We describe the resulting real-field problem, in the spirit of the finite
reductions for discrete causal models in \cite{Duarte}. Enumerate the
possible seed counts up to \eqref{bound}, use positive weights summing
to one at each node, and enumerate paths of seed indices in each regime.
Path weights are products of seed weights. Introduce variables for the unit
outputs and the entries of each subunit table along the paths. Finite
alphabets can be indexed by integers. Impose the following constraints.
\begin{enumerate}
\item Tables are stochastic and replaced outputs are prescribed. Compute
the subunit joint law by \eqref{sub} and its marginals by finite sums.
\item Compare every two natural occurrences of a given node, also across
regimes. For equal seed indices and equal inputs require equal outputs,
using exactly the input comparisons in Lemma~\ref{compression}. This
equates entire tables at a subunit node.
\item Test the required parent probabilities and assignment probabilities
on observational histories. For the latter sum the weights of seed
indices producing the assignment at the given input.
\item Aggregate path weights at equal observable values. Match the supplied
law or impose a common law supported on at most \(N\) points. For rivals require
unequal target probabilities or a discrepancy in target mass at some
point of the union of the two finite target supports.
\end{enumerate}
All tests are finite Boolean combinations of polynomial comparisons.
Conversely, consistent outputs on these finitely many inputs extend by
defaults to Borel mechanisms. All unit outputs are finite, so lifts exist
by Lemma~\ref{kl}.

Order distinct atoms lexicographically and use their locations and positive
weights as coordinates, separately for each possible support size.
Real closed field quantifier elimination and semialgebraic sample points
\cite{BPR} decide the tests and furnish witnesses. The global test quantifies
over \emph{all} real observational coordinates in the specified class.
For scalar targets projection gives the entire attainable relation.
For law-valued targets an identified law equals the one from any compressed
compatible model, so its support is bounded by the number of paths.
Restricting to compatibility and absence of rivals therefore gives its
semialgebraic graph. The argument does not bound the support of every
attainable law at an observation with rivals.
\end{proof}

The seed bound uses no algebraicity. Exact representation matters even
to test positivity at a single observed binary subunit root. If
\(o=\delta_{\Ber(1/4)}\), a natural table \(\Ber(q)\) can have positive
probability exactly when \(q=1/4\). With a fast Cauchy name for \(q\)
this equality is undecidable, even under a promise that \(q\) is rational,
by the construction in Proposition~\ref{halting}.

The support bound is on \eqref{observation}, including the random probability
measure. A bound on the sizes of the physical alphabets cannot replace it,
as we now show.

\section{A fixed binary graph and two trees}\label{hard}

A binary subunit variable can carry a countable label in its success
probability. A unit node can read this label, but a subunit node sees
only its own row. The distinction matters in both directions of the
construction below. It restricts what a rival model can do, and it
dictates how we must realize the models that give different answers.

Write \(\cT\) for the space of downward closed trees on \(\N^{<\N}\)
with the topology of coordinatewise convergence of membership bits.
Write \([T]\) for the set of infinite branches of \(T\). We allow the
empty tree and use \(\operatorname{conv}\varnothing=\varnothing\).

\begin{theorem}[The identified set on a family of binary laws]\label{binary}
There are a fixed finite graph with binary endogenous variables, a query
\(\Pr_{\doo(B=1)}(W=1)\), and a map \((T_0,T_1)\mapsto o(T_0,T_1)\)
continuous in total variation, with countably supported values, such that
\begin{equation}\label{binaryset}
 \cI(o(T_0,T_1))=
 \operatorname{conv}\left\{\frac{7+2j}{128}:
                              j\in\{0,1\},\ [T_j]\ne\varnothing\right\}.
\end{equation}
The class requires subunit positivity at every subunit node and original
mechanism positivity at \(B=1\). The result holds with or without lifts.
\end{theorem}

We will arrange for each latent type to satisfy a list of Boolean clauses.
A type of a certain kind must choose a tree and supply a branch through it.
The observations fix the total weight of these types, and the intervention
measures the weight choosing tree one.

\subsection{The graph and the observable labels}

Two hidden unit bits \(U_1\to U_2\) form a type \(U=(U_1,U_2)\).
Three hidden subunit roots form a triple \(R=(R_1,R_2,R_3)\).
The hidden subunit \(H\) has just these three parents. The remaining
variables are observed and have the following complete parent lists.
An entry \(U\) or \(R\) denotes all its constituent bits.
\begin{center}
\begin{tabular}{@{}llll@{}}
\toprule
Node & Level & Unit parents & Subunit parents\\
\midrule
\(C\) & subunit & none & \(R,H\)\\
\(B\) & unit    & \(U\) & \(C\)\\
\(L\) & subunit & \(U,B\) & \(R,H\)\\
\(Y\) & unit    & \(U\) & \(L\)\\
\(W\) & unit    & \(Y\) & \(C\)\\
\bottomrule
\end{tabular}
\end{center}
Put \(\ct=Q_C(1)\) and \(\ltag=Q_L(1)\). The graph implies
\(\ct\perp U\). The treatment \(B\) reads \((U,\ct)\), and \(Y\) reads
only \((U,\ltag)\).

Enumerate the contexts \(z\) and the labels \(v\) specified below in two
fixed lists, starting at index zero. Encode each by \(2^{-i-4}\) in its own
list, writing \(c_z\) and \(t_v\) for the two codes. Context \(z\) means
\(\ct=c_z\), and label \(v\) means \(\ltag=t_v\). Give context \(z\) of
index \(i\) mass \(p_z=2^{-i-1}\). The first three contexts in order are
\(z_g,z_r,z_q\), so \(p_{z_q}=1/8\).
The observed two-variable subunit law is specified by the two margins and
\(Q_{\{C,L\}}(1,1)=0\). In every context prescribe
\begin{equation}\label{read}
                  W=\ind\{\ct=c_{z_q}\}Y .
\end{equation}
At \(B=0\) the label is always a special symbol \(\bot\), and \(Y=0\).
It remains to specify the masses of treated observations in each context.

\subsection{How an observed support imposes a clause}

Give each Boolean variable its own label. Write \((v,b)\) for the literal
\(v=b\), denoted by \(v\) or \(\neg v\) according as \(b=1\) or \(0\).
A clause is a finite or countable disjunction of literals on distinct
variables. In its context restrict the treated observations to the pairs
\((\ltag,Y)=(t_v,b)\) listed in the clause. At each type define
\[
             f_u(v)=K_Y(\{1\}\mid u,t_v),
\]
using the structural kernel even on unused inputs.

\begin{lemma}\label{clause}
For each type of positive mass, every Boolean assignment agreeing with
\(f_u(v)\) wherever \(f_u(v)\in\{0,1\}\) satisfies all the clauses.
\end{lemma}
\begin{proof}
Every type of positive mass occurs in every context by independence.
There it has positive treatment probability. Since the treated labels
are countable, some label occurs with positive probability in that
type and context. At this label the observed sign is forced, since the
clause uses the variable only once. The response at \(Y\) can read
neither the context nor the treatment. Thus \(f_u(v)\) equals the forced
sign, and the corresponding literal is true in every such assignment.
\end{proof}

For \(j=0,1\) use variables \(x_s^j\) indexed by finite strings.
The list of clauses for \(T_j\) requires the root to be true, every
\(x_s^j\) with \(s\notin T_j\) to be false, and
\[
                \neg x_s^j\ \vee\ \bigvee_{k\in\N}x_{s^\frown k}^j
                              \qquad(s\in\N^{<\N}).
\]
In the slot for testing \(s\notin T_j\), repeat the root clause if
\(s\in T_j\). This keeps the list of slots fixed. A branch satisfies the
list by marking its prefixes. Conversely, following true children from
the root produces a branch.

Introduce variables \(g,q,r\). Three contexts distinct from the readings
\(z_g,z_r,z_q\) impose
\begin{equation}\label{gate}
          (\neg r\vee q),\qquad(\neg r\vee\neg g),\qquad
          (r\vee\neg q\vee g).
\end{equation}
Together these say \(r=q(1-g)\). For each clause \(D^j\) in the list for
\(T_j\), include a context for the enlarged clause
\begin{equation}\label{challenge}
                   \neg g\ \vee\ (q=1-j)\ \vee\ D^j.
\end{equation}
When \(g=1\), the assignment must therefore exhibit a branch through
\(T_q\). When \(g=0\), the value of \(q\) is already recorded by \(r\).

\subsection{The supplied law and its implications}

Set \(h=7/16\) and \(d=1/8\), so \(2h+d=1\). All masses below are
conditional on the context, and all mass left over goes to the untreated
observation. Giving a literal mass \(w\) means putting that mass on
\(B=1,\ltag=t_v,Y=b\) for the literal \((v,b)\).

\paragraph{Reading the three variables.}
At \(z_g\) and \(z_r\) treat everyone and use labels \(g\) and \(r\),
respectively, with success probabilities \(d\) and \(h\) for \(Y\).
At \(z_q\) give \(q\) and \(\neg q\) mass \(1/4\) each.

\paragraph{Enforcing the relation between them.}
In each row of the following table give the three entries masses \(h,h,d\)
in column order, adding masses for a repeated literal. The column names
will also designate types in the realization.
\begin{center}
\begin{tabular}{@{}lccc@{}}
\toprule
Clause & \(F_0\) & \(F_1\) & \(G\)\\
\midrule
\(\neg r\vee q\) & \(\neg r\) & \(q\) & \(\neg r\)\\
\(\neg r\vee\neg g\) & \(\neg r\) & \(\neg g\) & \(\neg r\)\\
\(r\vee\neg q\vee g\) & \(\neg q\) & \(r\) & \(g\)\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{Testing the trees.}
In each context \eqref{challenge} give the first two literals mass \(1/16\)
each. Give the literals of \(D^j\) total mass \(1/16\), all to the sole
literal for a one-literal clause and in proportions \(2^{-i-1}\), \(i\ge0\),
for an infinite clause. Denote the individual masses by \(w_\ell\).

These prescriptions complete the observation. Each fixed context uses
at most one tree membership bit. Agreement on the bits used by the first
\(k\) contexts leaves at most \(2^{-k}\) mass on contexts where the laws
can differ, proving total variation continuity.

\begin{proof}[Proof of the upper inclusion in Theorem~\ref{binary}]
In a compatible model, draw \(U\) and then complete its bits by independent
Bernoulli variables with means \(f_U(v)\). Use \(\widehat v\) for the bit assigned
to label \(v\). Lemma~\ref{clause} makes all clauses hold. In particular,
\(\widehat q=\widehat r+\widehat g\widehat q\). The always-treated readings
and \(\ct\perp U\) give
\[
          \EE\widehat g=d,\qquad \EE\widehat r=h,\qquad
          \EE\widehat q=h+\Pr\{\widehat g=1,\widehat q=1\}.
\]
Put \(d_j=\Pr\{\widehat g=1,\widehat q=j\}\). Then \(d_0+d_1=d\) and \(d_j=0\)
whenever \([T_j]=\varnothing\).

We still have to relate the completed bit to the intervention.
On histories with the treatment randomizer integrated out, changing to
\(\doo(B=1)\) has density
\[
               \frac{\ind\{B=1\}}{K_B(\{1\}\mid U,\ct)}
\]
relative to observation. The denominator is positive almost surely, and
all other transitions are the same. Hence \eqref{read} persists and
the label at \(z_q\) after intervention is \(q\) almost surely. The
intervention leaves \((U,\ct)\) unchanged. Consequently
\begin{equation}\label{answer}
  \Pr_{\doo(B=1)}(W=1)=p_{z_q}\EE f_U(q)
                      =p_{z_q}\EE\widehat q
                      =\frac{h+d_1}{8}.
\end{equation}
This gives the upper inclusion,
including incompatibility if both trees are well founded.
\end{proof}

\subsection{Realizing every permitted split}

\begin{proof}[Proof of the reverse inclusion in Theorem~\ref{binary}]
Choose any admissible split \(d_0+d_1=d\) with \(d_j\ge0\) and choose
a branch of \(T_j\) whenever \(d_j>0\). The two bits of \(U\) can realize
the following four types by the chain rule.
\[
\begin{array}{c|cccc}
       &F_0&F_1&G_0&G_1\\ \hline
 \text{weight}&h&h&d_0&d_1\\
 (g,q,r)&(0,0,0)&(0,1,1)&(1,0,0)&(1,1,0)
\end{array}
\]
For \(F_b\) set all tree bits to \(b\). For \(G_j\) of positive weight
use the branch assignment for tree \(j\) and arbitrary bits for the other
tree. Give \(Y\) the bit of its label in its type and the value zero at
\(\bot\). We first specify the joint choice of treatment and label given
type and context, then implement that choice with the listed parents.

In the three contexts \eqref{gate} treat all types according to the table,
using the \(G\) column for both \(G_j\). Every selected literal is true.
At \(z_g,z_r\) treat everyone and use the indicated label. At \(z_q\)
treat each type having \(q=b\) with probability
\[
                   \frac{1}{4\Pr_U\{q=b\}}
\]
and use label \(q\) if treated. Both bit values have probability at least
\(h>1/4\), so the prescription is valid and yields mass \(1/4\) for each.

In a context \eqref{challenge} for tree \(j\), each positive-weight \(G_k\)
chooses one true literal \(\ell_k\). For \(k\ne j\) use \(q=1-j\).
For \(k=j\) use a true literal of \(D^j\). This type is treated with
probability \(w_{\ell_k}\) and then uses that literal. Of the two remaining
types, assign \(\neg g\) to \(F_j\), \(q=1-j\) to \(F_{1-j}\), and each
ordinary literal of sign \(b\) to \(F_b\). Give the assigned type joint
probability
\begin{equation}\label{allocation}
        \frac{w_\ell}{h}\left(1-
                   \sum_{k:\,\ell_k=\ell}d_k\right)
\end{equation}
of treatment with that literal, summing only over active types.
The remaining probability is for no treatment. Each \(F\) type receives
at least one positive mass and its total is at most \(3/(16h)<1\).
Multiplying \eqref{allocation} by \(h\) and adding the \(G_k\) contributions
restores \(w_\ell\) exactly. Every active type has positive treatment
probability in every context.

The subunit node \(L\) has no access to \(\ct\). To implement the choices,
let the three roots \(R\) be independent fair row bits, with their eight
configurations numbered \(0,\ldots,7\). Assign distinct rows
\(i(u)\in\{1,2,3,4\}\) to the four types. At \(H\) use a single unit
seed to draw \(z\) with probabilities \(p_z\) and then, conditionally on
\(z\), independent candidate labels \(v_u\) for the four types. Each has
the prescribed label law conditional on being treated in its type and
context. Use any candidate for an absent type. This draw selects the table
\[
 \Pr(H=1\mid R=i,\text{seed})=
 \begin{cases}
    8c_z,&i=0,\\
    8t_{v_u},&i=i(u),\\
    1/2,&i\in\{5,6,7\}.
 \end{cases}
\]
All entries lie strictly between zero and one. Take
\(C=\ind\{R=0,H=1\}\), so that \(\ct=c_z\). Given \((U,\ct)\), draw
\(B\) with the prescribed treatment probabilities. Its fresh
randomness preserves the conditional candidate laws. For \(B=1\) set
\(L=\ind\{R=i(U),H=1\}\). For \(B=0\) let \(L\) have success probability
\(8t_\bot\) on row 1 and zero on all other rows, using fresh row noise.

We have obtained the required label in each case and \(CL=0\) on every
row. Thus the full observed subunit law agrees. All subunit parent
configurations have positive probability. Implement \(W\) by \eqref{read}
and use arbitrary defaults at unused inputs. Lemma~\ref{kl} supplies the
lifts. Equation~\eqref{answer} now realizes the entire asserted set.
\end{proof}

\subsection{Compatibility, uniqueness and a uniform answer}

Recall that a coanalytic set is the complement of an analytic set.
We use completeness under continuous reductions from Baire space, giving
the space of laws its weak topology in the binary experiment.
For any coanalytic \(E\subseteq\Bai\) there is a continuous family \(T(x)\)
with \(x\in E\) exactly when \(T(x)\) is well founded
\cite[Theorem~5.3]{Marker}. Equivalently, analytic membership is the
existence of a branch. The reductions below are continuous even in total
variation.

\begin{corollary}\label{hardthm}
For the fixed graph and query of Theorem~\ref{binary}, compatibility is
analytic-complete, and absence of rivals is coanalytic-complete even by
reductions producing only compatible laws. The set of laws at which the
answer exists and is unique is complete for differences of two analytic
sets. No total Borel function of the observation agrees with the answer
at every such law.
\end{corollary}
\begin{proof}
By \eqref{pairs}, compatibility and existence of rivals are analytic, so
the singleton locus is their difference. In \eqref{binaryset}, fixing
\(T_0\) without a branch reduces existence of a branch in \(T_1\) to
compatibility. Fixing \(T_0\) with a branch reduces well-foundedness of
\(T_1\) to absence of rivals and ensures compatibility. For analytic
\(P,Q\subseteq\Bai\), choose continuous tree families having branches on
\(P\) and \(P\cap Q\), respectively. Exactly one tree has a branch precisely
on \(P\setminus Q\).

For the last assertion take disjoint coanalytic \(E_0,E_1\subseteq\Bai\)
that cannot be separated by a Borel set \cite[Proposition~5.23]{Marker}.
Choose \(T_j(x)\) well founded precisely on \(E_{1-j}\). At least one
tree always has a branch. On \(E_j\) only tree \(j\) has one. The inverse
image of \(7/128\) under a putative Borel answer composed with this reduction
would contain \(E_0\) and miss \(E_1\), a contradiction.
\end{proof}

There is a finite-program consequence even for observations given to
arbitrary accuracy in total variation. Use computable enumerations of the
contexts and labels. Fix \(T_0=\{0^n:n\ge0\}\) and take
\(T_1\) to contain the root and the strings of \(n\ge1\) zeros for which
a given machine has not halted within \(n\) steps. Each membership bit is
computable by bounded simulation. The context and literal tails have
effective geometric bounds and all atoms have rational coordinates and
masses. Truncating both lists and assigning the omitted mass to a fixed
atom gives computable finite approximations. The answer is unique precisely
when the machine halts. Thus no terminating decision procedure works on
all these descriptions of compatible laws.

\section{Global identification when the policy varies}\label{global}

The preceding reduction fixed the query and varied the observation.
Global identification quantifies over all observations. In the next graph
this question reduces to deciding whether a treatment policy is constant.

\begin{proposition}\label{halting}
Global identification of a binary outcome probability is undecidable for
total rational-valued policies given by finite programs on a countable
parent alphabet. With computable real policy entries given by fast Cauchy
names, binary alphabets suffice.
\end{proposition}

\begin{proof}
Let a hidden binary unit \(U\) be a parent of the observed binary unit \(X\)
and of the observed subunit \(Z\). Add just the arrows
\(X\to Z\to A\to Y\), with \(A\) a binary subunit and \(Y\) a binary
unit, both observed. Set \(X=1\) and replace the mechanism at \(A\) by
\(\Ber(k(z))\). Require original positivity at both assignments and full
within-unit support for \(Z\). Write \(M=Q_A(1)\).

If \(k\equiv c\) is constant, intervention gives \(M=c\). Positivity at this
policy gives \(\Pr(M=c)>0\) under observation. Since \(Y\) reads only
\(M\), the answer is \(\Pr(Y=1\mid M=c)\).

If \(k\) is nonconstant, mix a common full-support law with a point mass at
each of two distinguishing inputs, obtaining laws \(\mu_0,\mu_1\) with
different integrals of \(k\). Take \(U\) fair and set the probabilities of
\(X=1\) at \(U=0,1\) to \(1/4,3/4\), respectively. Let \(Q_Z\) take
the two values \(\mu_0,\mu_1\). In the first model use probability \(1/2\)
for \(\mu_1\) everywhere. In the second change it only at \(X=1\), to
\(7/8,3/8\) at \(U=0,1\), respectively. Its observational weight there is
\[
               \tfrac14\cdot\tfrac78+\tfrac34\cdot\tfrac38=\tfrac12 .
\]
Use the policy \(k\) naturally and draw \(Y\sim\Ber(M)\) in both models.
The observations coincide. Setting \(X=1\) restores the prior weights of
\(U\), so the interventional weights of \(\mu_1\) are \(1/2\) and \(5/8\).
The difference of the outcome means is
\(\tfrac18\int k\,d(\mu_1-\mu_0)\ne0\). Thus global identification is
equivalent to constancy of \(k\).

On \(\N\) put \(k(0)=1/4\) and
\[
   k(n+1)=\tfrac14+\tfrac12\ind\{\text{machine }e
                                  \text{ halts within }n\text{ steps}\}.
\]
This is a total program, constant exactly for nonhalting machines. On
\(\{0,1\}\) take \(k(0)=1/4\) and add \(2^{-s-2}\) to this value at
input 1 if the machine halts at step \(s\), adding zero otherwise.
Simulation for \(n\) steps computes this entry within \(2^{-n}\).
Either decision procedure would decide halting.
\end{proof}

For a jointly Borel parameterization of queries and admissible codes,
global identification is coanalytic, by projecting pairs of rivals.
The bound is attained if the queried event may vary. To see this, keep
only \(U,X,Z\) in the last graph with \(Z\) binary and set \(X=1\).
Embed \(\Bai\) homeomorphically into a Cantor set in \((1/4,3/4)\)
by coding integers as blocks of zeros terminated by ones. The image, the
sequences with infinitely many ones in Cantor coordinates, is Borel.
For \(T\in\cT\) let \(E_T\) be the image of \([T]\). Membership
\(p\in E_T\) is jointly Borel in \((p,T)\).
The interventional probability of \(Q_Z(1)\in E_T\) is globally identified
if \(T\) is well founded, since then the event is empty. Otherwise take
\(\mu_1\) with success probability in \(E_T\) and \(\mu_0=\Ber(1/8)\)
in the preceding pair. Their different mixture weights give different
answers. This proves coanalytic completeness for this family.

Both global reductions vary part of the query. They leave undecided whether
there is a finite graphical test for global identification with finite
alphabets, rational interventions given explicitly and a fixed node query
without a support bound.

\section{Sharp bounds for the subunit instrument}\label{instrument}

Return to \eqref{marginal}. The observed subunit variables \(Z,A\) have
finite alphabets, and the observed unit outcome \(Y\) takes values in a
standard Borel space \(\cY\). The only hidden variable is a unit variable
\(U\), with an unrestricted latent space large enough to encode extra
labels, for example \([0,1]\). The complete list of arrows is
\[
          U\longrightarrow A,\qquad U\longrightarrow Y,\qquad
          Z\longrightarrow A,\qquad A\longrightarrow Y .
\]
We consider observation and one intervention replacing the treatment table
by \(b_\st\). We assume that \(Z\) has full within-unit support almost
surely and impose no further restrictions except when explicitly stated.
Throughout this section the supplied observation is compatible in the
class under consideration.

\subsection{Which responses are observed?}

The observed joint law within a unit determines \(R=Q_Z\) and the whole
table \(B=Q^{A\mid Z}\). Here \(B\) denotes the natural treatment table.
Let \(\cB\) be the space of such tables and \(\cM\) the simplex of treatment
distributions. Equations~\eqref{sub} and \eqref{unit} give
\begin{equation}\label{iv}
      R\perp(U,B),\qquad M=m(R,B),\qquad
      Y\mid U,B,R\sim K_{U,M}.
\end{equation}
Write \(M_\st=m(R,b_\st)\), and put
\begin{equation}\label{pairsiv}
 \beta=\Law(B),\qquad \sigma=\Law(M_\st),\qquad
 \pi=\Law(B,M),\qquad \alpha=\beta\otimes\sigma.
\end{equation}
We compare \(\pi\) and \(\alpha\) on \(\cB\times\cM\).
The first describes pairs that occur naturally. The second keeps a copy
of the natural table as a label while the policy supplies \(M_\st\).
Independence in \eqref{iv} is what makes this second law a product.

Let \(\rho=\Law(U)\), \(\rho_b=\Law(U\mid B=b)\), and let
\(G(b,m)\) be an observational conditional law of \(Y\) given \((B,M)\).
There is a structural version
\begin{equation}\label{structg}
     G_K(b,m)=\int K_{u,m}\,\rho_b(du),\qquad
     \Law_{\doo(B=b_\st)}(Y)=\int G_K(b,m)\,\alpha(db,dm).
\end{equation}
Indeed, even given \(B,R\), the posterior of \(U\) is \(\rho_B\), which
proves \(G_K=G\) \(\pi\)-almost everywhere. Averaging \(\rho_b\) under
\(\beta\) restores \(\rho\), proving the second equality.

Choose a Borel set \(N\) carrying the singular part of \(\alpha\) relative
to \(\pi\), so that \(\pi(N)=0\) and \(\alpha|_{N^c}\ll\pi\).
We can remove the whole slice \(b=b_\st\) from \(N\), since both laws
restrict to \(\beta\{b_\st\}\delta_{b_\st}\otimes\sigma\) there.
Only pairs in \(N\) can cause ambiguity in \eqref{structg}. If
\(\alpha\ll\pi\), integrating \(G\) against \(\alpha\) gives the
adjustment of \cite[Eq.~(31)]{WB}.

\begin{example}[Two policies with a common marginal]\label{common}
Take \(Y\) binary. Let \(U\) be a fair bit and \(R(1)\) independently uniform on
\(\{1/4,3/4\}\). List a binary table by its success probabilities at
\(Z=0,1\). Let \(B\) take the values \(b_\st=(.5,.5)\) and \(b_1=(.4,.8)\),
the probability of \(b_\st\) being \(1/4,3/4\) at \(U=0,1\), respectively.
The treatment probabilities are
\[
\begin{array}{c|cc}
 &R(1)=1/4&R(1)=3/4\\ \hline
 b_\st & .5&.5\\
 b_1 & .5&.7
\end{array}.
\]
Both natural tables can supply the target marginal. Thus the probability
of \(Y=1\) under the policy is
\[
     \sum_b\Pr(B=b)\Pr(Y=1\mid B=b,M(1)=.5).
\]
Suppose every observed cell has success probability \(1/2\). A fair
outcome independent of its parents realizes these data. If we allow the
outcome to read \((U,B,R)\) directly, a second response is possible.
At \(b_\st\) use probabilities \(7/8,3/8\) at \(U=0,1\) and keep \(1/2\)
elsewhere. The posterior weights at \(b_\st\) are \(1/4,3/4\), giving
the same observed mean. The intervention gives \(5/8\) instead of \(1/2\).
The two entries in the first column explain why this second response is
excluded by \eqref{iv}. It assigns different probabilities at fixed
\(U\) and fixed \(M\).
\end{example}

\subsection{Without a positivity requirement at the policy}\label{without}

Fix a Borel event \(E\subset\cY\) with both \(E\) and \(E^c\) nonempty.
Write \(g(b,m)=G(b,m)(E)\). If no positivity requirement is imposed on the
natural probability of \(b_\st\) given \(U\), the attainable set is exactly
\begin{equation}\label{noatom}
       \left[\int_{N^c}g\,d\alpha,\quad
             \int_{N^c}g\,d\alpha+\alpha(N)\right].
\end{equation}
For the outer bounds use \eqref{structg}. For the converse, start with any
compatible model and replace \(U\) by a pair \((u,b)\) drawn from the
old joint law of \((U,B)\). Let the natural table copy \(b\). Keep the
old response \(K_{u,m}\) off \(N\), and on \(N\) use a fixed mixture of
two point masses, one in \(E\) and one in \(E^c\). This is an allowed
response to the new latent parent and \(m\). No observation changes, and
varying the mixture gives the whole interval.

If lifts are required, the rows seen by \(Y\) take values in the finite
alphabet of \(A\). By Lemma~\ref{kl} the original model has a predictor
\(P_u\) of finite mean divergence in both regimes. Mix it equally with
the two point masses. Off \(N\) the divergence increases by at most
\(\log 3\), and on \(N\) it is at most \(\log 3\) by convexity. The
latent root has no row input and admits its own law as predictor.
Thus both endpoints remain attainable with lifts.

\subsection{Consequences of original mechanism positivity}

Now impose original mechanism positivity. Put
\[
      p(u)=\Pr(B=b_\st\mid U=u)>0\quad(\rho\text{-a.e.}),\qquad
      a=\beta\{b_\st\}=\int p\,d\rho>0 .
\]
The observed law \(G_\st(m)=G(b_\st,m)\) is defined \(\sigma\)-almost
everywhere. Write \(g_\st(m)=G_\st(m)(E)\). The pairs at which there is
room to change the event probability are
\begin{equation}\label{amb}
       A_E=\{(b,m)\in N:0<g_\st(m)<1\}.
\end{equation}
Define the contribution from the other pairs by
\begin{equation}\label{lower}
       L_E=\int_{N^c}g\,d\alpha+
                \int_{N\setminus A_E}g_\st(m)\,\alpha(db,dm).
\end{equation}
These quantities are independent of the choices of versions and singular
support, up to the null sets in the indicated integrals.

\begin{theorem}[Sharp bounds]\label{width}
With original mechanism positivity, the closure of the attainable set for
the probability of \(E\) under \(b_\st\) is
\begin{equation}\label{widthformula}
                       [L_E,\ L_E+\alpha(A_E)] .
\end{equation}
Every interior value is attained. The event probability is identified
exactly when \(\alpha(A_E)=0\). The entire outcome law is identified
exactly when \(G_\st(m)\) is a point mass for \(\alpha|_N\)-almost every
\((b,m)\). These statements hold in both experiments.
\end{theorem}

\begin{proof}[Proof of the outer bounds]
Bayes' rule gives the measure identity
\begin{equation}\label{equiv}
        \rho_{b_\st}(du)=\frac{p(u)}a\,\rho(du),\qquad
        aG_\st(m)=\int p(u)K_{u,m}\,\rho(du)
                   \quad(\sigma\text{-a.e. }m).
\end{equation}
In particular \(\rho_{b_\st}\) is equivalent to \(\rho\). Thus wherever \(g_\st(m)\)
equals zero or one, \(K_{u,m}(E)\) equals that value for \(\rho\)-almost
every \(u\), for \(\sigma\)-almost every such \(m\). Integrate first in
\(m\) and then disintegrate \(\rho\) over \(b\). This forces
\(G_K(b,m)(E)=g_\st(m)\) for \(\alpha\)-almost every such pair, including
pairs in \(N\). On \(N^c\) the response is observed. On \(A_E\) bounding
the event probability by zero and one proves the asserted bounds.
\end{proof}

There is a difficulty in attaining either bound. The latent copy of \(b\)
used for \eqref{noatom} would produce \(b_\st\) with probability zero
whenever \(b\ne b_\st\). Giving it a small chance of producing \(b_\st\)
may change the outcome distribution observed at that table. We must
restore that distribution for every outcome event simultaneously.

\section{Attaining the bounds}\label{attain}

Continue with an observation compatible under original mechanism
positivity in the experiment under consideration. For the upper endpoint
put \(J=E\), and for the lower endpoint put
\(J=E^c\). To attain the chosen endpoint we must put probability one on
\(J\) at almost every pair in \(A_E\). We first ask for this only on a
Borel subset \(D\subseteq A_E\). Setting \(D=A_E\) will test attainment of the chosen
endpoint in Theorem~\ref{width}.

\subsection{A criterion for changing the missing responses}

\begin{theorem}[Attainment criterion]\label{criterion}
A compatible model with original mechanism positivity can satisfy
\(G_K(b,m)(J)=1\) almost everywhere on \(D\) under \(\alpha\) if and only if
there exist a Borel weight \(\eta:\cB\to(0,1]\) and a Borel probability
kernel \(H_{b,m}\) on \(\cY\) satisfying the following conditions.
We require \(H_{b,m}(J)=1\) \(\alpha|_D\)-almost everywhere and
\begin{equation}\label{budget}
      \int \ind_D(b,m)\eta(b) H_{b,m}\,\beta(db)
                      \ \le\ aG_\st(m)
                     \qquad(\sigma\text{-a.e. }m).
\end{equation}
The inequality is between measures. In the experiment with lifts one
also requires a Borel predictor \(P_b^H\) on \(\cY\) satisfying
\begin{equation}\label{budgetkl}
          \int_D\KL(H_{b,m}\|P_b^H)\,\alpha(db,dm)<\infty.
\end{equation}
\end{theorem}

\paragraph{The scalar criterion.}
In the ideal experiment, or for finite \(Y\) in either experiment, these
conditions reduce to the existence of a Borel weight
\(\eta:\cB\to(0,1]\) with
\begin{equation}\label{scalar}
      \int\ind_D(b,m)\eta(b)\,\beta(db)
                      \ \le\ aG_\st(m)(J)
                      \qquad(\sigma\text{-a.e. }m).
\end{equation}
The weight may approach zero. Each table \(b\) must carry the same weight
across its missing section, since the natural choice of a table is
independent of the instrument law that determines \(M_\st\).

\begin{proof}[Necessity in Theorem~\ref{criterion}]
Take a model realizing the requirement on \(D\).
Since \(G_K(b,m)\) averages \(K_{u,m}\) over \(\rho_b\), its concentration
on \(J\) implies the same concentration for \(\rho_b\)-almost every \(u\)
at \(\alpha|_D\)-almost every pair.

By disintegration, \(p>0\) holds \(\rho_b\)-almost surely for
\(\beta\)-almost every \(b\).
Choose the least \(n=n(b)\ge1\) with
\[
       S_b=\{u:p(u)\ge 1/n\},\qquad q_b=\rho_b(S_b)\ge 1/2 .
\]
This is a measurable choice by the countable search. Put
\(\xi_b=\rho_b(\cdot\mid S_b)\) and \(\eta(b)=q_b/n(b)\).
Where the search fails, set \(\eta(b)=1\) and take a fixed default
law for \(\xi_b\). For \(\beta\)-almost every \(b\) we have
\(\eta(b)\xi_b=\ind_{S_b}\rho_b/n(b)\) and \(q_b\ge1/2\), whence
\begin{equation}\label{truncate}
        \eta(b)\xi_b(du)\le p(u)\rho_b(du),\qquad
        \xi_b(du)\le2\rho_b(du).
\end{equation}
Set \(H_{b,m}=\int K_{u,m}\xi_b(du)\). The first inequality and
\eqref{equiv} give \eqref{budget} after integrating in \(b\).
For lifts choose the old finite-risk predictor \(P_u\) from
Lemma~\ref{kl} and let \(P_b^H=\int P_u\xi_b(du)\). Joint convexity
and the second inequality give
\[
 \int_D\KL(H_{b,m}\|P_b^H)\,d\alpha
 \le 2\iint\KL(K_{u,m}\|P_u)\,\rho(du)\sigma(dm)<\infty .
\]
The last integral is the old interventional risk without rows. Keeping
at least half the posterior mass is what bounds the risk in
\eqref{budgetkl} without a factor of \(\eta(b)\).
\end{proof}

\subsection{Splitting the latent population}

\begin{proof}[Sufficiency in Theorem~\ref{criterion}]
Start with any compatible model. Write \(\kappa_u\) for the conditional
law of \(B\) given \(U=u\), and remove the target table from the joint law
to obtain
\[
            \nu(du,db)=\ind\{b\ne b_\st\}\rho(du)\kappa_u(db).
\]
Choose \(0<\eps<1/2\) and set
\[
 c(u,b)=\eps p(u)\eta(b),\qquad
 r(u)=p(u)-\int_{b\ne b_\st}c(u,b)\,\kappa_u(db).
\]
In particular \(r(u)\ge(1-\eps)p(u)\). Replace the latent population by
two groups, retaining \(R\) independently.
\begin{enumerate}
\item Labels \((u,b)\) with \(b\ne b_\st\) have mass measure
\((1+c(u,b))\nu(du,db)\). At this label produce \(b\) with probability
\(1/(1+c(u,b))\) and \(b_\st\) with the remaining probability.
\item Labels \((u,b_\st)\) have mass measure \(r(u)\rho(du)\) and always
produce \(b_\st\). We call this group the reserve.
\end{enumerate}
Forgetting the extra label restores the old joint distribution of
\((U,B)\), since the mass diverted to \(b_\st\) plus the reserve equals
\(p(u)\rho(du)\) at each \(u\). This also verifies normalization.
Each group gives the target policy positive probability almost surely.

In the first group use the response
\[
 K'_{u,b,m}=
 \begin{cases}
     H_{b,m}, &(b,m)\in D,\\
     K_{u,m}, &(b,m)\notin D .
 \end{cases}
\]
An observation with \(B\ne b_\st\) is unchanged because \(\pi(D)=0\).
To restore the distribution at \(b_\st\), give every reserve label
the same response
\begin{equation}\label{reserve}
      L_m=\frac{aG_\st(m)-\int c(u,b)K'_{u,b,m}\,\nu(du,db)}
                         {r_0},\qquad r_0=\int r(u)\,\rho(du).
\end{equation}
Before replacing \(K\) by \(K'\), the numerator was
\(\int r(u)K_{u,m}\rho(du)\), which dominates \((1-\eps)aG_\st(m)\).
The extra measure subtracted is bounded above by
\[
  \int \ind_D(b,m)c(u,b)H_{b,m}\,\nu(du,db)
  \le\eps\int\ind_D(b,m)\eta(b)H_{b,m}\,\beta(db)
  \le\eps aG_\st(m).
\]
The numerator is therefore nonnegative. Its mass is \(r_0\), independent
of \(m\). The identities hold on a \(\sigma\)-full Borel set, as can be
checked on a countable generating algebra. Use a fixed probability
elsewhere. Equation~\eqref{reserve} restores the full outcome law at
\(b_\st\) conditional on \(R\), and hence preserves all of \eqref{observation}.

Under intervention the \(c\)-weighted terms cancel. At target input \(m\)
the new outcome law averaged over the latent population is
\begin{equation}\label{cancel}
    r_0 L_m+\int (1+c(u,b))K'_{u,b,m}\,\nu(du,db)
                =aG_\st(m)+\int K'_{u,b,m}\,\nu(du,db).
\end{equation}
Moreover, given a natural table \(b\ne b_\st\), the new posterior is
concentrated on first-group labels with that very \(b\), with old
coordinate distributed as \(\rho_b\). Thus the new structural response
on \(D\) is \(H_{b,m}\), as required. Off \(D\) the structural average
is unchanged \(\alpha\)-almost everywhere.

It remains to check the lifts when required. Again choose an old predictor
\(P_u\) with finite mean risk in both regimes. In the first group use
\((P_u+P_b^H)/2\). The divergence is bounded by \(\log 2\) plus the
divergence to the relevant component. On natural draws producing
\(b\ne b_\st\) only the old risk occurs almost surely. On natural draws
producing \(b_\st\) and on intervention draws, the first-group measures
are \(c\nu\otimes\sigma\) and \((1+c)\nu\otimes\sigma\), respectively.
Both are dominated by \(2\nu\otimes\sigma\), so the old intervention risk
and \eqref{budgetkl} suffice.

For the reserve use \(P_\st=\int P_u\,\rho_{b_\st}(du)\).
Joint convexity on the observed \(b_\st\) stratum of mass \(a>0\) gives
\(\int\KL(G_\st(m)\|P_\st)\sigma(dm)<\infty\).
Equation~\eqref{reserve} implies \(L_m\le(1-\eps)^{-1}G_\st(m)\).
For any probabilities \(L,G,P\) with \(L\le C G\),
\begin{equation}\label{entropybound}
        \KL(L\|P)\le \log C+C\bigl(\KL(G\|P)+1/e\bigr).
\end{equation}
Indeed, when the right side is finite, split the log density through \(G\),
bound the first term by \(\log C\), and retain only the positive part
of the second. The discarded negative part under \(G\) has size at most
\(1/e\) since \(x\log x\ge-1/e\). This proves finite risk for the reserve
in both regimes, completing the lift by Lemma~\ref{kl}.

Finally, evaluating \eqref{budget} on \(J\) gives \eqref{scalar}.
Conversely, under \eqref{scalar} use \(H_{b,m}=G_\st(m)(\cdot\mid J)\)
on \(D\) wherever \(G_\st(m)(J)>0\), and a default elsewhere.
This gives \eqref{budget} since the weighted integral is bounded by
\(aG_\st(m)(\cdot\cap J)\). For finite \(Y\) a uniform predictor suffices
in \eqref{budgetkl}. The endpoint assertion follows because equality
in either bound requires the extreme response on \(A_E\) almost everywhere.
\end{proof}

\subsection{Approaching the bounds}

\begin{proof}[Completion of the proof of Theorem~\ref{width}]
For either choice of \(J\), put
\[
              D_n=A_E\cap\{(b,m):G_\st(m)(J)\ge1/n\}.
\]
On \(D_n\) take \(H_{b,m}=G_\st(m)(\cdot\mid J)\) and use the constant
weight \(\eta=a/n\). Inequality \eqref{scalar} holds, and the construction
of the conditional kernel gives \eqref{budget}. Even for general outcomes
with lifts, \(H_{b,m}\le nG_\st(m)\) on \(D_n\), so \eqref{entropybound}
with \(P_\st\) proves \eqref{budgetkl}. The resulting probability differs
from the chosen bound by at most \(\alpha(A_E\setminus D_n)\), which tends
to zero. Mixing two compatible constructions by placing the selector in
\(U\) preserves independence of \(R\), positivity and the observation.
The selector also permits separate finite-risk predictors. This proves
attainment of every interior value.

Apply the event criterion to a countable separating algebra of outcome
events. A probability taking only the values zero and one there is a point
mass. Indeed, intersect the countably many measure-one choices of a set
or its complement. This intersection has measure one and contains at most
one point. Removing the union of the exceptional null sets now proves the
criterion for the whole outcome law.
\end{proof}

Suppose that \(\beta\) is concentrated on a countable set and that either
\(Y\) is finite or we work in the ideal experiment. Then \eqref{scalar}
has a simple form. For each atom \(b\) put
\(D_b=\{m:(b,m)\in A_E\}\). The endpoint is attained exactly when
\begin{equation}\label{atomtest}
   \operatorname*{ess\,inf}_{m\in D_b,\ \sigma}G_\st(m)(J)>0
                    \qquad\text{whenever }\sigma(D_b)>0 .
\end{equation}
Necessity follows from the single contribution \(\beta\{b\}\eta(b)\)
in \eqref{scalar}. For sufficiency take \(\eta(b)\) to be \(a\) times
this essential infimum, using \(a\) on null sections. Outside a countable
union of \(\sigma\)-null sets, each contributing weight is at most
\(aG_\st(m)(J)\), which proves \eqref{scalar} by averaging.

\begin{example}[An unattained upper bound]\label{unattained}
Take binary \(Z,A,Y\), and let \(R(1)\) have positive masses summing to one
at \(r_n\downarrow1/4\) in \((1/4,1/2)\). Use two equally likely tables
independently of \(R\), the target \((.1,.9)\) and the constant \((.75,.75)\).
Identifying a binary marginal with its success probability, write
\(m_n=.1+.8r_n\). Set the success probability of \(Y\) at \(m_n\) to
\(m_n-.3\) and at \(.75\) to \(1/2\). A constant latent parent suffices.
All the target inputs are missing for the second table. For \(E=\{1\}\)
the conditional probabilities \(g_\st(m_n)\) are positive but tend to zero,
while \(1-g_\st(m_n)\) is bounded away from zero. Thus \eqref{atomtest}
gives the exact set \([L_E,L_E+1/2)\).
\end{example}

\subsection{An endpoint lost under the finite-sample requirement}

Can the information condition \eqref{budgetkl} alone exclude an endpoint?
For a countable outcome space it can. We construct an observation compatible
in both experiments. In the observed outcome law a rare event reveals a
large amount of information. At the upper endpoint the same information
would have to be revealed with certainty on the missing pairs.

\begin{example}\label{loss}
Let \(Z\) have three values and \(A\) be binary. Write the instrument law
as \(R=(1-x-y,x,y)\). Choose pairwise distinct rationals \(d_n\in[1/2,1]\),
\(n\ge1\), and let the treatment tables, listed by success probabilities,
be
\[
     b_\st=(0,1,0),\qquad b_n=(0,1,d_n),\qquad
     \beta\{b_\st\}=a=\tfrac12,\quad \beta\{b_n\}=s_n=2^{-n-1}.
\]
The induced success probabilities are \(x\) and \(x+d_ny\). Put
\(x_0=1/4\) and \(k_n=2^{4^n}\). Choose \(x_{n,i}\in(1/3,3/8)\),
\(1\le i\le k_n\), so the ratio of any two distinct indexed differences
\(x_{n,i}-x_0\) is irrational. At each choice only countably many points
are excluded.

Give \((x,y)=(x_{n,i},1/3)\) mass \(s_n/k_n\). Distribute the remaining
half of the mass with positive weights on all pairs
\[
          \left(x_0,\frac{x_{n,i}-x_0}{d_j}\right),
                      \qquad j\ne n,\quad 1\le i\le k_n .
\]
All three coordinates of \(R\) are positive. Among the natural tables,
only \(b_n\) fails to produce \(x_{n,i}\). Indeed, on the first group of
instrument laws every nontarget table gives a value greater than \(3/8\).
On the second group, an equality
\[
          x_0+(d_l/d_j)(x_{n,i}-x_0)=x_{n',i'}
\]
forces \((n,i)=(n',i')\) by irrationality, and then \(l=j\).

Take \(U\) constant and the table independent of \(R\). Let the outcome
space consist of \(0\) and the labels \((n,i)\). Set \(g_n=2^{-3n}\) and
give \(Y\) law
\[
          (1-g_n)\delta_0+g_n\delta_{(n,i)}
                   \quad\text{at }m=x_{n,i},
          \qquad \delta_0\quad\text{elsewhere}.
\]
For \(E=\cY\setminus\{0\}\) the ambiguous pairs, up to null sets, are
exactly \((b_n,x_{n,i})\). The other missing pairs have marginal \(x_0\),
where the outcome is forced to be zero. The model admits a lift. The predictor assigning
mass \(1/2\) to zero and \(s_n/k_n\) to \((n,i)\) has divergence at most
\(\log 2+g_n\log(k_n/s_n)\) at \(x_{n,i}\), uniformly bounded in \(n\).
At other inputs its divergence is \(\log 2\).

For the upper endpoint the weight \(\eta(b_n)=ag_n/s_n=4^{-n}\) satisfies
\eqref{scalar}, with \(\eta(b_\st)=1\). The ideal experiment therefore
attains it. But \eqref{budget} and concentration on \(E\) force
\(H_{b_n,x_{n,i}}=\delta_{(n,i)}\) for every \(n,i\), since the weight at
\(b_n\) must be positive. For any family of predictors the left side of
\eqref{budgetkl} is then
\[
     \sum_{n\ge1}\frac{s_n^2}{k_n}
        \sum_{i=1}^{k_n}\log\frac{1}{P^H_{b_n}\{(n,i)\}}
       \ \ge\ \sum_{n\ge1}s_n^2\log k_n=\infty .
\]
The inequality uses convexity of \(-\log\) and the unit mass bound in
each block. Each summand on the right equals \((\log 2)/4\).

We attain the lower endpoint in both experiments by taking
\(H_{b,m}=P_b^H=\delta_0\) and \(\eta=1\) in
Theorem~\ref{criterion}, since \(s_n\le a(1-g_n)\).
At \(x_{n,i}\) the observed pairs account for a fraction \(1-s_n\) of
the natural tables by mass. Summing over the \(k_n\) labels in each block gives
\[
 \begin{aligned}
   L_E &=\sum_{n\ge1}s_ng_n-\sum_{n\ge1}s_n^2g_n
         =\frac1{30}-\frac1{124}=\frac{47}{1860},\\
   \alpha(A_E)&=\sum_{n\ge1}s_n^2=\frac1{12}.
 \end{aligned}
\]
Thus the same observation gives the closed interval
\([47/1860,101/930]\) in the ideal experiment and the half-open interval
\([47/1860,101/930)\) when lifts are required.
\end{example}

\subsection{Computing the interval for finite observations}
Suppose \(o\) has finite support. Under original positivity the target
slice has positive mass. On each ambiguous section of positive mass
both event probabilities are bounded away from zero almost everywhere,
so \eqref{atomtest} holds for either choice of \(J\). The conditional
laws \(G_\st(m)(\cdot\mid J)\) admit a common uniform predictor on the
finite set of observed outcomes on that slice. Thus both endpoints are
attained even with lifts and an infinite outcome space. Without original
positivity the slice may be empty. The two-point construction of
Section~\ref{without} still gives both endpoints.

To compute the bounds, group observations
by \((B,M)\) and record \(g(b,m)\) at each group. For each natural table
\(b\) and instrument law \(r\) in their respective supports set
\[
     m_\st=m(r,b_\st),\qquad w=\beta\{b\}\Pr(R=r).
\]
Sum the following contributions to the lower bound and the width.
\begin{center}
\begin{tabular}{@{}lcc@{}}
\toprule
Condition & Lower bound & Width\\
\midrule
\((b,m_\st)\) observed & \(w g(b,m_\st)\) & \(0\)\\
Missing, original positivity and \(g_\st(m_\st)\in\{0,1\}\)
                  & \(w g_\st(m_\st)\) & \(0\)\\
All other missing pairs & \(0\) & \(w\)\\
\bottomrule
\end{tabular}
\end{center}

In Example~\ref{common}, change just the second table to \((.7,.7)\).
The target still treats half the unit, but the second table can no longer
supply that marginal. Its missing mass is \(1/2\). If the response at
the target table is a fair bit, the interval is \([1/4,3/4]\). If the
target table always gives \(Y=0\), original positivity forces the answer
to be zero. The same marginal is missing in both cases. What changes is
whether the outcome observed under the target policy leaves any freedom
for the units behind the other table.

\clearpage
\phantomsection

\end{document}